\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=27mm]{geometry}
\usepackage[expansion=false]{microtype}

\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Polynomial compactness gaps for two and three bipartite graphs},pdfauthor={Bernardo Quintero},pdfsubject={Extremal graph theory},pdfkeywords={Tur\'an numbers, compactness, subdivisions, generalized quadrangles, random algebraic method}}
\newcommand{\printdoi}[1]{\href{https://doi.org/#1}{doi:\,\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\,\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\title{\bfseries Polynomial compactness gaps\\for two and three bipartite graphs}
\author{Bernardo Quintero}
\date{23 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Forbidding several bipartite graphs can force a smaller polynomial
extremal number than forbidding any one of them. We give an explicit
pair of 2-connected graphs of girth eight whose individual extremal
numbers have order $n^{4/3}$ and whose joint extremal number is
$O(n^{94/71})$. We then construct a family of three graphs with joint
extremal number of order $n^{9/7}$ and minimum individual extremal
number of order $n^{4/3}$. The pair bound uses local moment estimates
to control intersections of subdivided complete bipartite graphs.
For the triple, a fixed-centre count gives the upper bound and a random
polynomial thins a symplectic quadrangle to give a matching lower bound.
Interpolation of values and first derivatives makes the lower-bound
proof elementary and gives an explicit, large fixed forbidden graph.
\end{abstract}
\begin{quote}\small
\end{quote}

\section{How much can forbidden graphs interact?}\label{intro}

Can two fixed graphs be much harder to avoid together than either
one is to avoid alone? We answer this question for two 2-connected
bipartite graphs of girth eight. A related construction with three
forbidden graphs determines the joint exponent exactly.

Throughout, graphs are finite and simple, and $n\ge2$.
Copies are ordinary, unlabelled, non-induced subgraphs.
For a finite family $\mathcal F$, let $\operatorname{ex}(n,\mathcal F)$
be the maximum number of edges of an $n$-vertex graph containing no
member of $\mathcal F$. We abbreviate the singleton case to
$\operatorname{ex}(n,F)$. All forbidden graphs are fixed as $n$ tends
to infinity. Constants may depend on them. The notation $X\ll Y$
means $X\le cY$ for a constant with the dependencies stated locally,
and $X\asymp Y$ means both inequalities.

The compactness question of Erd\H{o}s and Simonovits~\cite[Conjecture~1]{ES}
asks, in its nontrivial direction, whether
$\min_{F\in\mathcal F}\operatorname{ex}(n,F)$ is bounded by a constant
multiple of $\operatorname{ex}(n,\mathcal F)$.
The question must be restricted to families whose members contain cycles. The family $\{K_{1,2},2K_2\}$ has
joint extremal number one and linear individual extremal numbers,
as explained by Wigderson~\cite{W}. Here every forbidden graph
contains a cycle.

Write $S_j$ for the one-subdivision of $K_{3,j}$. Its three original
vertices in the first class are called bases, its $j$ other original
vertices centres, and the inserted vertices subdivision vertices.
A centre--base path of length two is called a spoke.
Figure~\ref{templates} shows the following three constructions.
\begin{itemize}
\item Form $J$ from two copies of $S_2$ on bases $x,y,z$ and $x',y,z$,
sharing only $y,z$. Add a fresh vertex adjacent to $x,x'$.
\item Take two disjoint copies of $S_3$ and choose a centre--subdivision
edge in each. To form $K$, identify their endpoints with the roles
reversed and suppress the duplicate edge.
\item Form $H_m$ from a vertex $u$ with three internally disjoint paths
to $y,z,\lambda$ of lengths $2,2,1$. For each $1\le i\le m$, add a
vertex $v_i$ with internally disjoint paths to $y,z,\lambda$ of lengths
$2,2,3$. All interior vertices are new and distinct. Write the last
path as $v_i,c_i,x_i,\lambda$. The initial five-edge tree is the
\emph{core}, and the seven edges added for each $v_i$ form a \emph{petal}.
\end{itemize}
The core and one petal form $S_2$ with centres $u,v_i$ and bases
$y,z,x_i$. These definitions specify actual graphs, with no additional
quotients included in the forbidden families.

% A dot is a vertex, including every small dot on a path.
\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,line width=.5pt,
    main/.style={circle,fill,inner sep=1.85pt},
    mid/.style={circle,draw,fill=white,line width=.5pt,inner sep=1.15pt},
    seam/.style={line width=1.4pt},
    bridge/.style={preaction={draw=white,line width=2.3pt}}]
  \begin{scope}
    \coordinate (y) at (1.85,2.27); \coordinate (z) at (1.85,0);
    \coordinate (x) at (.79,1.14); \coordinate (xx) at (2.91,1.14);
    \foreach \i/\p in {.10/x,1.48/x,2.22/xx,3.60/xx}{
      \draw (\i,1.14) node[main]{} -- node[mid]{} (\p);
      \foreach \t in {y,z} \draw (\i,1.14) -- node[mid,pos=.60]{} (\t);
    }
    \draw[bridge] (x) -- (1.85,.68) node[mid]{} -- (xx);
    \node[main,label=above:$y$] at (y) {};
    \node[main,label=below:$z$] at (z) {};
    \node[main] at (x) {}; \node at (.89,1.425) {$x$};
    \node[main] at (xx) {}; \node at (2.79,1.425) {$x'$};
    \node at (1.85,-.94) {$J$};
  \end{scope}
  \begin{scope}[xshift=4.45cm]
    \foreach \angle in {0,180}{
      \begin{scope}[rotate around={\angle:(2.14,1.14)}]
        \coordinate (a) at (.88,2.28); \coordinate (b) at (.88,0);
        \coordinate (c) at (.79,1.62);
        \foreach \x in {.04,1.38}{
          \foreach \t in {a,b,c} \draw (\x,1.14) -- node[mid]{} (\t);
          \node[main] at (\x,1.14) {};
        }
        \foreach \t in {a,b} \draw (1.89,.97) -- node[mid,pos=.18]{} (\t);
        \draw[bridge] (c) -- (2.39,1.31);
        \foreach \t in {a,b,c} \node[main] at (\t) {};
      \end{scope}
    }
    \draw[seam] (1.89,.97) node[main]{} -- (2.39,1.31) node[main]{};
    \node at (2.14,-.94) {$K$};
  \end{scope}
  \begin{scope}[xshift=9.13cm]
    \coordinate (u) at (1.9,2.30); \coordinate (l) at (1.9,0);
    \coordinate (y) at (.38,1.80); \coordinate (z) at (3.42,1.80);
    \coordinate (v) at (.38,.5); \coordinate (w) at (3.42,.5);
    \foreach \a/\b in {y/v,z/w,y/w}
      \draw (\a) -- node[mid,pos=.33]{} (\b);
    \draw[bridge] (z) -- node[mid,pos=.25]{} (v);
    \foreach \a in {v,w}
      \draw (\a) -- node[mid,pos=.333]{} node[main,pos=.667]{} (l);
    \draw[seam] (y) -- node[mid]{} (u) -- node[mid]{} (z);
    \draw[bridge,seam] (u) .. controls (2.35,1.44) and (2.35,.79) .. (l);
    \node[main,label=above:$u$] at (u) {};
    \node[mid,label=below:$\lambda$] at (l) {};
    \node[main,label=left:$y$] at (y) {};
    \node[main,label=right:$z$] at (z) {};
    \node[main,label=left:$v_1$] at (v) {};
    \node[main,label=right:$v_2$] at (w) {};
    \node at (1.9,-.94) {$H_2$};
  \end{scope}
\end{tikzpicture}
\caption{The three constructions. Each filled or open dot is a vertex.
In $K$ the bold edge belongs to both copies of $S_3$, with the roles
of its ends reversed. The bold tree in $H_2$ is the core. Add further
copies of a petal at $y,z,\lambda$ to obtain $H_m$.}
\label{templates}
\end{figure}

\begin{theorem}\label{pair}
The graphs $J,K$ satisfy
\[
\operatorname{ex}(n,J)=\Theta(n^{4/3}),\qquad
\operatorname{ex}(n,K)=\Theta(n^{4/3}),\qquad
\operatorname{ex}(n,\{J,K\})=O(n^{94/71}).
\]
Both graphs are bipartite and 2-connected, have girth eight and maximum
degree four, and have respectively 21 and 28 vertices.
\end{theorem}
The elementary graph properties in the theorem follow directly from
the construction. Each $S_j$ for $j\ge2$ is 2-connected and has girth
eight. The two copies in $J$ share two vertices and its added path
is an ear. A cycle crossing between the copies without using that
ear consists of two $y$--$z$ paths, each of length at least four.
A cycle using the ear has length at least ten. In $K$, a path
between the shared edge endpoints that avoids that edge has length
at least seven in either copy. Thus no new short cycle arises.
The copies in $K$ also share two vertices, so $K$ is 2-connected.
The counts are
\[
\begin{array}{c|ccc}
 & |V| & |E| & \Delta\\ \hline
J&21&26&4\\
K&28&35&4
\end{array}
\]
and the displayed constructions show that both graphs are bipartite.

The difference between the individual exponent and this joint upper
exponent is $2/213$. We do not determine the sharp joint exponent
for this pair.

\begin{theorem}\label{triple}
Set $m_0=7540^7+25$. For each fixed integer $m\ge m_0$, the family
$\mathcal F_m=\{C_6,K,H_m\}$ satisfies
\[
\operatorname{ex}(n,\mathcal F_m)=\Theta_m(n^{9/7}),\qquad
\min_{F\in\mathcal F_m}\operatorname{ex}(n,F)=\Theta(n^{4/3}).
\]
The upper bound $O_m(n^{9/7})$ holds for every fixed $m\ge2$.
\end{theorem}
For $m\ge2$, the graph $H_m$ is bipartite and 2-connected,
with $6+5m$ vertices and $5+7m$ edges. Indeed, the core together with any one petal forms an $S_2$,
and these copies share the core. Its girth is eight.
In the underlying $K_{3,m+1}$ with parts $\{y,z,\lambda\}$ and
$\{u,v_1,\ldots,v_m\}$, the paths replacing a four-cycle have total
length at least eight. A longer cycle has at most one path of length
one and all its other replacement paths have length at least two.

The gap in Theorem~\ref{triple} is exactly
$4/3-9/7=1/21$, measured from the minimum of the individual extremal numbers. We prove no individual $O(n^{4/3})$
bound for $H_m$. Whether $C_6$ is needed in $\mathcal F_m$
remains open here. The two theorems concern different forbidden families.

OpenAI~\cite[Chapter~10, Theorem~1.1]{O} gives a finite-family
counterexample with joint upper bound $O(n^{21/16})$ and individual
lower bounds $\Omega(n^{4/3})$. Its upper exponent is smaller than
$94/71$. Its family includes $C_4,C_6$ and admissible quotients of
two templates. Our contribution in Theorem~\ref{pair} is to keep
exactly two graphs. Theorem~\ref{triple} determines the joint
exponent $9/7$ exactly for a different family of three graphs.
The geometric witnesses and the template idea come from that work.
Our $J$ is its template $J_0$. To obtain $K$ from its $K_0$, which
joins centres $d_1,d_2$ of two disjoint $S_3$ copies by an edge,
choose subdivision neighbours $t_1,t_2$ and identify $d_1$ with $t_2$
and $t_1$ with $d_2$. The three resulting copies of the joining edge
are suppressed to one. These identifications preserve the bipartition
and are injective within each subdivision. The graph $H_2$ is an
admissible quotient of $J_0$, obtained by identifying one centre from each block, then their
subdivision neighbours toward $y$ and toward $z$ respectively,
and finally identifying their subdivision neighbours toward $x,x'$
with the joining vertex. The resulting common centre and its
three incident edges form the five-edge core together with $y,z$. Our proofs below use the explicit graph definitions.
The distance-two arguments below develop its Lemmas~3.1--3.3 and
Proposition~4.2. The local moment estimates also build on
Conlon, Lee and Janzer~\cite[Section~4]{CJL}.

Tardos~\cite[Section~7]{T} records the question of interacting graph
pairs and the conjectured pair of Faudree and Simonovits consisting
of $C_4$ and the one-subdivision of $K_4$, citing their manuscript
\emph{On a class of degenerate extremal graph problems II}.
Our pair is different. We make no claim concerning that conjectured
pair or the smallest possible orders of interacting graphs.

The two upper bounds face different intersection problems. In the
pair problem the host may have many short cycles, so the moment
estimates must control coincident subdivision vertices before copies
can be joined. With $C_6$ forbidden, a girth-eight extraction makes
these intersections rigid. Keeping one centre and its incident
subdivision vertices then gives the triple upper bound. The lower
bound keeps each edge of an affine quadrangle when one random
polynomial vanishes there. Derivative tests separate a bounded set
of nonsingular petals from rare collections of singular petals.

Section~\ref{reduction} gives the common orientation reduction.
Sections~\ref{local}--\ref{individual} prove the pair upper bounds.
Section~\ref{fixed} proves the triple upper bound. Section~\ref{geometry}
gives the individual geometric lower bounds and the coordinates
used in Sections~\ref{polynomial}--\ref{thinning} for the matching
joint lower bound. Section~\ref{scope} discusses the method and
its limitations.

\section{Reducing to one orientation}\label{reduction}
Let $G$ be a $K$-free graph.
Pass to a bipartite subgraph with at least half the edges. For an
ordered edge \((u,t)\), ask whether, for every set of at most 13
vertices outside this edge, there is an \(S_3\) that avoids the set
and contains the edge $ut$, with $u$ a centre and $t$ a subdivision vertex of a spoke at $u$.
If the answer is yes in both directions, choose a first copy, then
avoid its other 13 vertices in choosing the second. This gives \(K\).

If \(K\) is absent, orient each edge in a failing direction and
choose a blocking set witnessing its failure. Keep the more frequent
direction, say from \(A\) to \(B\). Independently mark every vertex
with probability \(1/2\) and retain an edge if both endpoints are
marked and every member of its blocking set is unmarked. Some outcome
retains at least a \(2^{-15}\) fraction of the oriented edges under
consideration. Including the bipartite cut and the choice of direction,
we retain at least $2^{-17}$ of the original edges. An \(S_3\) with original vertices in \(A\) would
avoid the blocking set at each of its edges incident with a centre.
This is impossible, as every vertex of the copy is marked.

We use the regularization lemma in the form of
Conlon, Lee and Janzer~\cite[Lemma~2.1]{CJL}, following Jiang and
Seiver~\cite{JS}. For each $0<\eta<1$ there is $C=C(\eta)$ such that,
for $c\ge1$ and sufficiently large $n$, every graph with at least
$c n^{1+\eta}$ edges has a subgraph on
$N\ge n^{(\eta-\eta^2)/(2+2\eta)}$ vertices with at least
$(2c/5)N^{1+\eta}$ edges and maximum degree at most $C$ times
its minimum degree. We apply this to the marked subgraph,
keeping the inherited classes. It suffices
to bound the minimum degree \(d\) by \(O_C(N^{23/71})\) whenever
the resulting graph \(G\) has \(N\) vertices and maximum degree at
most \(Cd\). Indeed an input with arbitrarily large ratio to
\(n^{1+23/71}\) would give such subgraphs with arbitrarily large
ratio of \(d\) to \(N^{23/71}\), with a fixed \(C\). The same
reduction with \(1/3\) in place of \(23/71\) applies to \(K\)
alone. In both applications the regularization constant depends
only on the target exponent, and the new order is at least a positive
power of the original one. The edge-count coefficient loses at most
a constant factor, and the average degree is at most \(Cd\).
In estimates below the constants may depend on \(C\), and
we take \(d\) large.

\section{A local incidence bound}\label{local}
Retain the bipartition and the bounds \(d\le\deg_G(v)\le Cd\)
from Section~\ref{reduction}. Until Section~\ref{gluing}, the only
forbidden-subgraph hypothesis we use is the absence of \(S_3\)
with original vertices in \(A\). Write \(B_t=N_G(t)\) for \(t\in B\).
A pair in \(A\) is heavy if it has at least nine common neighbours
in \(G\). The heavy graph is \(K_{3,3}\)-free by greedy choice of
nine distinct subdivision vertices. Hence any sufficiently large set
in \(A\) has a constant fraction of its pairs, and also of its triples,
containing no heavy pair. Indeed a heavy clique of order six is impossible.
Apply Ramsey's theorem to obtain a triple with no heavy pair in
every subset of a fixed sufficiently large size, then average.

Join pairs with one to eight common neighbours in a simple graph
\(R\) on \(A\). Assign each such edge one of its common neighbours
as its colour. This assignment is fixed for the remainder of the
pair proof, except where a temporary assignment is explicitly made.
All bounds are uniform in the assignment. Write \(\Gamma\) for neighbourhoods in \(R\). Its
maximum degree is \(O(d^2)\) and every colour has support of size
\(O(d)\).

For \(U\subseteq A\), write \(h=|U|,\ k_t=|B_t\cap U|\) and
\(e=e(R[U])\). The count of ordered two-edge paths with distinct
endpoints in \(U\) satisfies
\begin{equation}
 P(U):=\sum_{t\in B} k_t(k_t-1)\ll dh+e.                     \label{p1}
\end{equation}
Indeed small \(k_t\) contribute \(O(\sum k_t)=O(dh)\), while for
large \(k_t\) a constant fraction of the pairs give edges of \(R[U]\),
each counted at most eight times in the blocks. In particular
$e(R)\asymp Nd^2$. Indeed $|A|,|B|\ge N/(C+1)$ by the degree
bounds, so $P(A)\gg Nd^2$, whereas $Nd=o(Nd^2)$ as $d$ grows.

For an ordered triple \(T\) of distinct vertices of \(U\), let \(r_U(T)\)
count common neighbours in \(R[U]\) at which the three edges to \(T\)
have distinct colours. We need two facts.

\begin{enumerate}
\item We always have \(r_U(T)\ll d\). At most two centres can have
   pairwise disjoint sets of colours, since three give the forbidden
   \(S_3\). The at most six colours in a maximal packing meet the set
   of colours of every centre, and each occurs on at most \(Cd\)
   vertices.
\item If \(T\) contains no heavy pair, it even has \(O(d)\) common
   neighbours in all of \(R\), without the colour condition. A repeated
   colour belongs to the common neighbourhood in \(G\) of a pair of
   the triple. There are at most 24 such colours, each on at most
   \(Cd\) vertices.

\end{enumerate}
\textbf{Third moment.} Putting \(W=\sum_T r_U(T)\), we have
\begin{equation}
 \sum_T r_U(T)^3 \ll W+d^4 P(U).                            \label{p2}
\end{equation}
For sufficiently large \(r=r_U(T)\), the maximal packing argument
gives a colour \(t\) and a fixed position of \(T\) such that
\(\gg r\) centres have that colour on the edge to that position.
These centres and the vertex at this position all belong to \(B_t\).
There are \(\gg r^3\) ordered triples of such centres with no heavy
pair. To count them in reverse, choose \(t\), the position, the
corresponding vertex and the three centres in \(O(k_t^4)\) ways
for each \(t\) with \(k_t\ge4\). Each of the other two vertices
of \(T\) is a common \(R\)-neighbour of the centres, giving
\(O(d^2)\) choices. Since \(\sum_{t:k_t\ge4} k_t^4\ll d^2P(U)\), summing
gives \(O(d^4P(U))\). Bounded \(r\)
contributes \(O(W)\). This is the star concentration and reverse
count from \cite[Lemma~4.5, Corollary~4.6 and proof of Theorem~4.1]{CJL},
in a localized moment form.

\textbf{Local bound.} We claim
\begin{equation}
 P(U)\ll dh+h^{5/3}+d^{1/2}h^{3/2}.                        \label{p3}
\end{equation}
We may suppose \(h>0\) and \(e\) larger than a sufficiently large
constant times \(dh\), so \(P(U)\ll e\). Vertices of degree at least
\(6Cd\) in \(R[U]\) account for at least \(e\) of the sum of degrees.
At each such vertex of degree \(k\), greedily choosing three neighbours
with different colours gives \(\gg k^3\) ordered triples. Therefore
\[
 e^3/h^2\ll W,\qquad W^3\le h^6\sum_T r_U(T)^3
                     \ll h^6(W+d^4 e).
\]
If \(W\ge d^4e\), this gives \(e\ll h^{5/3}\). Otherwise
\(e^8\ll h^{12}d^4\). This proves \eqref{p3}. Applying it to \(A\)
gives \(Nd^2\ll Nd+N^{5/3}+d^{1/2}N^{3/2}\), hence
\(d\ll N^{1/3}\). By Section~\ref{reduction} this establishes the individual
upper bound for \(K\). Also, \(W\ll Nd^6\) for \(U=A\) by maximum
degree in \(R\), and \(P(A)\ll Nd^2\) by maximum degree in \(G\), so
\begin{equation}
 \sum_T r_A(T)^3\ll Nd^6.                                  \label{p4}
\end{equation}

We need a bound on the blocks meeting $U$ in many points.
For every $U\subseteq A$ and every real $D\ge2$, with a constant
depending only on $C$, we have
\begin{equation}
  \sum_{t:k_t\ge D}k_t
     \ll \frac{dh+h^{5/3}}{D}+\frac{h^{3/2}}{\sqrt D}.        \label{p5}
\end{equation}
To see this, take \(U\) on one side and only the blocks with
\(b\le k_t<2b\) on the other, where \(b=2^i D\) and \(i\ge0\).
Rebuild the coloured graph for this subgraph. It still has no
\(S_3\) in the given orientation. In \eqref{p1} the small-block bound
remains \(O(dh)\), since the degrees in \(U\) are at most \(Cd\).
The colour supports, the two common-neighbour bounds and the bound
on \(k_t\) are now all \(O(b)\). Thus \eqref{p2} has \(b^4\) in place of
\(d^4\), and the proof of \eqref{p3} gives
\(O(dh+h^{5/3}+b^{1/2}h^{3/2})\) for the ordered paths in this
range, using \(b\ll d\) for nonempty ranges. Divide by \(b/2\)
and sum the geometric series. This conclusion concerns only actual
incidences, so it is independent of the temporary colourings.
The proof of the local bound does not use the maximum degree of
$R$, which may change during this step. We henceforth return to the original
colour assignment.

\section{A second count through a block}\label{block}
All notation from Section~\ref{local} is retained. We will use the third
moment twice more, this time to separate true multiplicities from
overlaps of colours. For \(t,s\in B\) put
\(c(t,s)=|B_t\cap B_s|\). For every \(t\),
\begin{equation}
 \sum_s c(t,s)^2\ll d^2.                                    \label{p6}
\end{equation}
Indeed \eqref{p1} with \(U=B_t\) bounds the sum of the falling squares
by \(O(d^2)\), and the first powers have sum at most \(Cd|B_t|\).

For \(v,w\in A\), put
\[
 p_{t,v}=|B_t\cap\Gamma(v)|,\quad
 q_{t,v,w}=|B_t\cap\Gamma(v)\cap\Gamma(w)|.
\]
For every \(t\),
\begin{equation}
 \sum_v p_{t,v}^3\ll d^4,\qquad
 \sum_{v,w} q_{t,v,w}^3\ll d^5.                              \label{p7}
\end{equation}
For large intersections, count ordered triples with no heavy pair
inside them. Every such triple in \(B_t\) admits \(O(d)\) common
\(R\)-neighbours by fact 2, giving \(O(d)\) choices for \(v\) or
\(O(d^2)\) for \((v,w)\). For bounded intersections use the sums
of first powers, at most \(O(d^3)\) and \(O(d^5)\), respectively,
by summing degrees and their squares over \(B_t\).

We distinguish three scales
\[
 L=d^{8/23},\qquad H=d^{18/23},\qquad P_0=d^{11/23}.
\]
The first limits the intersection of two colour supports, the
second splits a moment sum, and the third will be used at the
gluing step. The powers are chosen so that \(H^3=Ld^2\).

For \(t\in B\) and \(v\in A\) let \(U_t(v)\) be the subset of
\(B_t\cap\Gamma(v)\) consisting of vertices \(u\) for which the
colour \(s\) of \(uv\) satisfies \(c(t,s)\le L\).
Write \(p^*_{t,v}=|U_t(v)|\). For an ordered triple
\(I=(u_1,u_2,u_3)\) in \(B_t\) with no heavy pair and distinct
entries put \(b_t(I)=|\{v:I\subseteq U_t(v)\}|\).

\textbf{Link estimate.} We have
\begin{equation}
  \sum_{t,I} b_t(I)^2\ll Nd^3 H^2,\qquad
  \sum_{t,v} (p^*_{t,v})^3\ll Nd^3 H.                        \label{p8}
\end{equation}
The first estimate is immediate for \(b_t(I)\le H\), since there
are \(O(Nd^3)\) indices. Suppose \(b=b_t(I)>H\). At each counted
\(v\) the three colours on the edges to \(I\) include a member
of a fixed list of at most 30 colours depending only on \(I\).
For three distinct colours this follows from the maximal packing in
fact 1, and otherwise a repeated colour is on the list of fact 2.
For some position, say the first after permuting, a fixed colour
\(s\) occurs at that position for at least \(b/90\) choices of \(v\).
Consequently
\[
 u_1\in B_s\cap B_t,\qquad c(t,s)\le L,\qquad
 q_{s,u_2,u_3}\ge b/90.
\]
Fix \(s,u_2,u_3\). There are at most eight choices of \(t\), since
the pair \(u_2,u_3\) is not heavy. There are then at most $L$
choices of $u_1$. Thus each fixed position has at most $8L$
preimages in this reverse count. Charge \(b^2\ll q_{s,u_2,u_3}^3/H\) to this
choice, accounting for the position by a constant. By \eqref{p7} the total
is \(O(NLd^5/H)=O(Nd^3H^2)\).
Cauchy--Schwarz now gives \(\sum b_t(I)\ll Nd^3 H\).
Counting triples in \(U_t(v)\) as in \eqref{p7} gives the second bound
of \eqref{p8}, with bounded sizes again covered by first powers.

For an ordered triple \(T=(x,y,z)\) in \(A\), call a centre counted
by \(r(T)=r_A(T)\) good if every pair of its three colours has
block intersection at most \(L\). Denote the number of good centres
by \(g(T)\). The two estimates we need are
\begin{equation}
 \sum_T (r(T)-g(T))\ll Nd^6/L,\qquad
 \sum_{T:\,g(T)>C_0} g(T)^3\ll Nd^4 H^2                     \label{p9}
\end{equation}
for a sufficiently large constant \(C_0\).

For the first bound, \eqref{p6} gives
\(\sum_{t,s:\,c(t,s)>L} c(t,s)\ll Nd^2/L\).
After choosing the two colours and the centre in their intersection,
there are \(O(d^2)\) choices for the corresponding two bases and
\(O(d^2)\) for the third. For the second bound, repeat the reverse
count in \eqref{p2} with good centres only. If \(g(T)>C_0\), a colour \(t\)
on a fixed spoke, say at \(x\), is shared by a constant fraction
of the good centres. Choose a triple \(I\) with no heavy pair among
them in \(\gg g(T)^3\) ways. In reverse, given \(t,I\), choose
\(x\in B_t\) in \(O(d)\) ways. Both \(y,z\) are counted by
\(b_t(I)\), since all three centres are good and have colour \(t\)
at \(x\). Thus the cost is \(O(d\sum_{t,I} b_t(I)^2)\), proving \eqref{p9}.

\section{Many copies on distinct base triples}\label{copies}
Suppose \(d\ge N^{23/71}\), otherwise the joint bound is immediate.
There are \(\gg Nd^4\) ordered paths \(u,w,v\) in \(R\) with two
different colours \(t,s\) in this order. Indeed the degree sum is
\(\gg Nd^2\), giving the count of two-edge walks by Cauchy--Schwarz,
and same-colour walks including backtracking number \(O(Nd^3)\).
Keep only paths with \(p_{t,v},p_{s,u}\le d^{2/3}\).
The number discarded is at most
\[
 2Cd\sum_{t,v:\,p_{t,v}>d^{2/3}}p_{t,v}
    \ll Nd^{11/3},
\]
because \(u\in B_t\) and \(w\in B_t\cap\Gamma(v)\) for the
first condition.

Let \(m_{uv}\) count retained paths with fixed ordered endpoints.
Each fixed colour occurs in at most \(2d^{2/3}\) such paths, by
the two link restrictions. The paths in pairs with
\(m_{uv}\ge c d^4/N\) still total \(\gg Nd^4\) for small enough
fixed \(c>0\). As \(d^4/N\ge d^{21/23}\), we may greedily choose
three paths with all six colours different in \(\gg m_{uv}^3\)
ordered ways for each such pair. The three middle vertices in \(R\)
are distinct, since each edge has one assigned colour. They form the
base triple of a copy of \(S_2\) with centres \(u,v\), and the
colours are its six distinct subdivision vertices in \(B\).
By convexity the number of these ordered copies is at least
\[
  c'\,(Nd^4)^3/N^4=c'd^{12}/N.
\]

Remove the copies with a centre that is not good. By \eqref{p4}, \eqref{p9}
and Cauchy--Schwarz their number is at most
\[
  2\sum_T (r(T)-g(T))r(T)
  \le 2\left(\sum_T(r(T)-g(T))\right)^{1/2}
       \left(\sum_T r(T)^3\right)^{1/2}
  \ll Nd^6/\sqrt L.
\]
Remove also copies on triples with \(g(T)>C_0\). Among copies with
both centres good, these number at most
\(\sum_{g(T)>C_0}g(T)^3\ll Nd^4H^2\). These estimates use the
fixed colouring, so an ordered triple and an ordered pair of centres
specify at most one counted copy.

Finally, discard a base triple $T=(x,y,z)$ if any witness surviving the first two discards
uses a colour \(t\) at \(y\) with \(p^*_{t,z}>P_0\), or symmetrically
at \(z\) with \(y\) in place of \(z\). There are at most
\[
 O\left(d^3\sum_{t,z:\,p^*_{t,z}>P_0}p^*_{t,z}\right)
     \ll Nd^6 H/P_0^2
\]
such triples, by \eqref{p8}. For fixed \(t,z\), choose \(y\in B_t\), the
corresponding good centre in \(U_t(z)\), and \(x\) among the
\(O(d^2)\) neighbours of this centre in \(R\). Each triple now
supports at most \(C_0^2\) copies.

Write \(\mathcal T\) for the surviving triples. The three error
terms are bounded, respectively, by constant multiples of
\[
Nd^{6-4/23},\qquad Nd^{6-10/23},\qquad Nd^{6-4/23}.
\] It follows that
\begin{equation}
 d^{12}/N\ll Nd^{6-4/23}+|\mathcal T|.                       \label{p10}
\end{equation}
We retain the error term throughout, so no assumption about the
size of its implicit constant is needed.

\section{Gluing without unintended intersections}\label{gluing}
Fix one remaining witnessing copy for each \(T\in\mathcal T\).
For each remaining ordered \(y,z\) let \(X\) be the set of retained
third bases \(x\), and \(M=|X|\). For \(x\in X\) let \(D_x\)
contain the nine vertices of its fixed copy other than \(y,z\),
including \(x\). Put \(X_a=\{x\in X:a\in D_x\}\). Then
\begin{equation}
 \sum_a |X_a|=9M,\qquad |X_a|\ll d^2 P_0.              \label{p11}
\end{equation}
If \(a=x\) there is one possibility, and if \(a\) is a centre
then \(x\in\Gamma(a)\). A subdivision vertex on the spoke at \(x\)
requires \(x\in B_a\). On a spoke at \(y\) its centre belongs
to \(U_a(z)\), of size at most \(P_0\) by the
discard rule, and each possible centre gives \(O(d^2)\) choices
for \(x\). The same argument covers the spokes at \(z\).

For \(\lambda\in B\) let \(k_\lambda\) be the number of \(x\in X\)
adjacent to \(\lambda\) with \(\lambda\notin D_x\). We have
\(\sum k_\lambda\ge (d-6)M\). Two distinct contributors \(x,x'\)
with disjoint \(D_x,D_{x'}\) would give \(J\), using \(\lambda\)
as the fresh vertex. If \(J\) is absent, every ordered pair thus
shares at least one \(a\). In particular, for each \(\lambda\) with
\(k_\lambda>0\), one of the nine vertices \(a\) in the set of a
fixed contributor belongs to the sets of at least
\(k_\lambda/9\) contributors, counting the fixed one as well.

Let \(D=A_0 d^{15/23}\) for a sufficiently large constant \(A_0\).
With \(h_a=|X_a|\), \eqref{p5} gives
\[
\begin{aligned}
 (d-6)M
 &\le 9ND+9\sum_a \sum_{\lambda:\,|B_\lambda\cap X_a|\ge D}
                   |B_\lambda\cap X_a|\\
 &\le 9ND+C_1\sum_a\left(
   \frac{dh_a+h_a^{5/3}}D+\frac{h_a^{3/2}}{\sqrt D}\right).
\end{aligned}
\]
Indeed the first term covers \(k_\lambda<9D\), and otherwise the
chosen \(a\) is included in the inner sum. By \eqref{p11} we have
\(h_a\ll d^{57/23}\), so \(h_a^{2/3}/D\ll d/A_0\) and
\(\sqrt{h_a/D}\ll d^{21/23}/\sqrt{A_0}\).
As \(\sum h_a=9M\), first choosing \(A_0\) large and then \(d\)
large makes the last sum including its coefficient at most \(dM/2\).
Thus \(M\ll N d^{-8/23}\) for every \(y,z\).
Now \eqref{p10} gives
\[
 d^{12}/N\ll Nd^{6-4/23}+N^3 d^{-8/23}.
\]
If the first term dominates, \(d^{6+4/23}\ll N^2\).
Otherwise \(d^{12+8/23}\ll N^4\). Both give \(d\ll N^{23/71}\),
as claimed.

\section{The individual upper bound for the first graph}\label{individual}
We now assume only that \(J\) is absent. Take a bipartite cut and
regularize at exponent \(1/3\) as in Section~\ref{reduction}, omitting the
orientation and marking steps. We explain why the third moment
argument still works when the graph may contain many copies of
\(S_3\).

Change the heavy threshold from 9 to 13 and build \(R\) on pairs
with one to twelve common neighbours. There is no heavy clique of
order eight. On its eight vertices we could realize \(J\) by using
distinct common neighbours for its thirteen two-edge paths, including
the joining path. Thus the same Ramsey bound holds, with a changed
constant, and \eqref{p1} still gives \(e(R)\asymp Nd^2\). Consequently the
sum of \(r(T)=r_A(T)\) over all triples is \(\asymp Nd^6\), by
the three-colour greedy count of Section~\ref{local} and maximum degree.

Call a triple robust if it has twenty centres with pairwise disjoint
colour sets, each of size three. For fixed \(y,z\), at most one
\(x\in B_t\) gives a robust triple \((x,y,z)\), for every \(t\).
Otherwise take two such vertices \(x,x'\). For the first triple
choose two centres avoiding \(x'\) and the colour \(t\). For the
second choose two centres avoiding \(x\), the first two centres,
\(t\) and the six used colours. Each forbidden centre or colour
rules out at most one of the twenty candidates in the corresponding
family. This gives \(J\), with \(t\) on the joining path.

The robust triples account for only \(O(Nd^5)\) in the sum of \(r(T)\).
Indeed, for each \(u\in\Gamma(y)\cap\Gamma(z)\) there are at most
\(Cd\) robust choices of \(x\in\Gamma(u)\), since \(\Gamma(u)\)
is covered by the at most \(Cd\) blocks containing \(u\). Sum over
\(u\) and the \(O(d^4)\) ordered choices of \(y,z\) at \(u\).

For the nonrobust triples a maximal packing now uses at most 57
colours, so the bound \(O(d)\) for the number of rainbow centres
holds for them. If there is no heavy pair, they have \(O(d)\)
common neighbours even without the colour restriction. To repeat \eqref{p2}
for nonrobust triples it remains to check that we can choose the
three centres in \(B_t\) to form a nonrobust triple with no heavy
pair. In any sufficiently large subset of \(B_t\) of size \(h\),
there are \(\gg h^3\) ordered triples with no heavy pair, and at
most \(h^2\) robust ones by the preceding uniqueness property.
Thus a constant proportion is available as required.
The reverse count gives
\(\sum_{T\ \mathrm{nonrobust}}r(T)^3\ll Nd^6\).
By H\"older,
\[
  (Nd^6)^3\ll
  \left(\sum_{T\ \mathrm{nonrobust}}r(T)\right)^3
  \le N^6\sum_{T\ \mathrm{nonrobust}}r(T)^3\ll N^7d^6.
\]
This proves \(d\ll N^{1/3}\), finishing the individual bound.

\section{Counting petals from one fixed centre}\label{fixed}
Fix $m\ge2$, and let $G$ be an $n$-vertex graph avoiding $\mathcal F_m$. By
Gy\H{o}ri, Kensell and Tompkins~\cite[Theorem~1]{GKT}
we can keep at least \(3/8\) of its edges in a bipartite subgraph
of girth at least eight.

Apply the reduction of Section~\ref{reduction}, before regularization,
to obtain a bipartition $A\cup B$ with no $S_3$ having its original
vertices in $A$. This preserves a fixed positive fraction of the
edges and the girth-eight property.

By successively deleting low-degree vertices we can now assume that
the minimum degree \(d\) is at least a constant times the original
edge count divided by \(n\). More explicitly, starting with \(e>0\)
edges after marking, delete vertices of degree less than \(e/(2n)\).
At least \(e/2\) edges remain. We need only show \(d=O_m(n^{2/7})\)
for \(d\) large.

On \(A\) join two distinct vertices when they have a common neighbour.
Call them related and colour their pair by that neighbour. The colour
is unique, and all pairs of any triangle have the same colour. These
facts follow from the absence of four- and six-cycles. For unrelated
distinct \(y,z\), their common neighbours in this auxiliary graph form
an independent set. Otherwise two related members would make triangles
with \(y\) and \(z\), forcing \(y,z\) to be related. Thus a triple
of pairwise unrelated vertices has at most two common neighbours.
Three would give an \(S_3\), since a repeated colour would relate
two vertices of the triple or two of their common neighbours.

Fix \(u\in A\). Let \(D\) be its degree in the bipartite graph and
\(b\) its number of related vertices, so \(b\ge D(d-1)\).
For each vertex \(v\in A\) distinct from and unrelated to \(u\)
let \(Z_v\) consist of the vertices related to both \(u,v\).
The nonbacktracking four-edge walks from \(u\) are precisely
the choices of \(v\) and a member of \(Z_v\), since the girth
is at least eight. Hence
\[
                  \sum_v |Z_v|\ge b(d-1)^2 .
\]
If \(b(d-1)^2<6n\) we already have \(d=O(n^{1/4})\).
Otherwise count ordered triples of distinct elements \(y,z,x\)
of \(Z_v\). They are pairwise unrelated and give a copy of \(S_2\).
There are
\begin{equation}
            \gg b^3(d-1)^6/n^2                               \label{e2}
\end{equation}
such choices including \(v\), by convexity or by ignoring sets
of size less than three and taking a third moment.

Group these choices by \(y,z\) and the colour \(\lambda\) of \(ux\).
There are at most \(b^2D\) groups. Within one group, distinct choices
have distinct \(x\), since \(u\) and at most one other centre cover
\(x,y,z\). They also have distinct \(v\). Otherwise \(v,x,x'\)
would make a triangle of colour \(\lambda\), relating \(u\) to \(v\).
All centres including \(u\) belong to the independent set of common
neighbours of \(y,z\). No \(x_i\) can be a centre since it is unrelated
to \(y\). All subdivision vertices on the spokes of distinct centres
are distinct by independence. At \(u\) the three colours are fixed,
and distinct. Thus \(m\) choices in the group give an honest \(H_m\).
Comparison with \eqref{e2} gives
\[
 b^3(d-1)^6/n^2\ll_m b^2D,\qquad (d-1)^7\ll_m n^2.
\]
This proves the joint upper bound without any maximum-degree assumption.

\section{Symplectic quadrangles and individual lower bounds}\label{geometry}
Over a finite field \(E\) of order \(Q\), take the incidence graph
of the projective points and the totally isotropic projective lines
of a four-dimensional nondegenerate alternating space. We denote it
by \(W(Q)\), using \emph{line} for a two-dimensional vector subspace.
This is the classical symplectic generalized quadrangle
\cite{PT}, whose incidence graphs give the familiar girth-eight
constructions~\cite{Benson}. There are $(Q^4-1)/(Q-1)=(Q+1)(Q^2+1)$ projective points.
The incidence graph has this many vertices in each part and degree $Q+1$.
Indeed, the lines at a point correspond to the projective points
of the two-dimensional quotient of its perpendicular space by the
point. Two points determine at most one line, and a projective
triangle of pairwise incident lines with three distinct intersections
would span a totally isotropic subspace of dimension at least three.
Thus the girth is at least eight. In an \(S_2\) the bases are pairwise
unrelated. If two were related, the triangles through either centre
would force repeated colours in the copy.

For point bases \(x,y,z\), two distinct centres force \(x,y,z\)
to lie in a vector plane, by taking the perpendicular space of the
span of the centres. This plane is the span of \(y,z\) and is
nondegenerate since \(y,z\) are unrelated. No two distinct points in
it can lie on a common isotropic line. In \(H_m\) the distinct
third bases \(x_i\) would all lie on the line \(\lambda\).
This excludes \(H_m\) in this orientation for \(m\ge2\), in every characteristic.

For line bases \(y,z\), fix also the line \(u\) and point \(\lambda\)
of the core. Any core extending to a petal has disjoint \(y,z\), so
the alternating pairing identifies them as dual spaces. Take dual
bases \(e_1,e_2\) of \(y\) and \(f_1,f_2\) of \(z\), with
\(\langle e_i,f_j\rangle=\delta_{ij}\), chosen so that
\[
 u=\langle e_2,f_1\rangle_{\rm span},\qquad
 \lambda=[e_2+\kappa f_1],\quad \kappa\in E^\times .
\]
Indeed take \(e_2\) on \(u\cap y\). The annihilator of \(e_2\)
in \(z\) is \(u\cap z\), and \(\lambda\) is neither intersection.
Write \(l=e_2+\kappa f_1\).

A new centre \(v\) meets \(y,z\), with the intersection on \(y\)
different from \([e_2]\). In these coordinates isotropy gives, for some \(t\in E\),
\[
 a=e_1+t e_2,\qquad b=f_2-t f_1,\qquad v=\operatorname{span}(a,b).
\]
The point of \(v\) collinear with \(\lambda\) is uniquely determined,
since \(\langle l,a\rangle=-\kappa\) and \(\langle l,b\rangle=1\).

Consequently \(c=[a+\kappa b]\) and
\begin{equation}
 x=\operatorname{span}(l,a+\kappa b),\qquad
 a+\kappa b=e_1+\kappa f_2+t(e_2-\kappa f_1).                 \label{e3}
\end{equation}
These formulae give two different obstructions.

\begin{itemize}
\item In even characteristic \(x\) is fixed, so two petals with distinct
  \(x\)'s are impossible. Together with the point argument this
  excludes \(H_m\).
\item In odd characteristic \(x\) determines \(t\), since \(e_2-\kappa f_1\)
  and \(l\) are independent. Thus no three line bases have three
  centres in a subdivided \(K_{3,3}\). Indeed one centre supplies
  \(u\) and its meeting point \(\lambda\) with the third base \(x\).
  The other two would give two values of \(t\) for the same \(x\).
  This excludes \(K\), which needs both orientations.

\end{itemize}
This proves the individual lower bounds for $K$ and $H_m$ by choosing \(Q\) from
powers of two or powers of three and adding isolated vertices. Consecutive powers of two or three change
the order by a bounded factor, so the lower bounds hold for every
sufficiently large $n$.
The classical bound $\operatorname{ex}(n,C_6)=O(n^{4/3})$
\cite{BS} also follows from the
girth-eight extraction in Section~\ref{fixed} and the radius-three tree at
minimum degree $d$, which contains at least
$1+d+d(d-1)+d(d-1)^2$ distinct vertices. Thus the minimum in Theorem~\ref{triple} is of order \(n^{4/3}\).
The even-characteristic examples avoid both \(C_6\) and \(H_m\),
and the odd-characteristic examples avoid both \(C_6\) and \(K\).
Thus \(\operatorname{ex}(n,\{C_6,H_m\})\) and
\(\operatorname{ex}(n,\{C_6,K\})\) both have order \(n^{4/3}\).

We now exclude $J$ from the even-characteristic quadrangles,
completing the lower bounds in Theorem~\ref{pair}.
For point bases, each $S_2$ forces its three bases into the
nondegenerate vector plane spanned by the shared bases $y,z$.
Thus $x,x'$ cannot lie on a common isotropic line, which rules out
the added joining path.

For line bases $y,z$, the pairing identifies $z$ with the dual of $y$.
Choose an isomorphism $D_0:y\to z$ so that
$\langle a,D_0a'\rangle$ is alternating and nondegenerate.
The common transversals of $y,z$ are precisely
$\operatorname{span}(a,D_0a)$, indexed by projective directions $[a]$ in $y$.
A third line base, disjoint from $y,z$, is the graph of an invertible
map $W_0:y\to z$. Each meeting with a common transversal supplies
an eigendirection of $D_0^{-1}W_0$. If two different directions have
eigenvalues $\alpha,\beta$, isotropy of that graph gives
\[
(\alpha+\beta)\langle a,D_0a'\rangle=0.
\]
In characteristic two these eigenvalues coincide, so two directions
force $W_0$ to be a scalar multiple of $D_0$. Distinct such graphs
are disjoint. The two third line bases in $J$ therefore cannot meet
at its joining vertex. This excludes $J$ in both orientations.
Together with the upper bounds in Sections~\ref{local},
\ref{gluing} and~\ref{individual}, this completes Theorem~\ref{pair}.

\section{Interpolation and nonsingular solutions}\label{polynomial}
We keep each edge according to one random polynomial. To control
the maximum number of surviving petals we will test the derivatives
as well as the values. We include elementary proofs of the two
needed facts over a field \(k\).

\begin{lemma}\label{interpolation}
At $s$ distinct points of $k^r$, one can prescribe all values and
first derivatives of a polynomial of total degree at most $2s-1$.
\end{lemma}
\begin{proof}
For a chosen point take a product of \(s-1\)
affine linear forms equal to one there, one vanishing at each other
point. Its square has zero value and zero derivative at all other
points. Multiplying that square by an affine linear polynomial gives
arbitrary value and gradient at the chosen point, by the product
rule. Sum these polynomials. In particular a uniform random polynomial
over a finite field, of total degree at most $d_0$ for any fixed $d_0\ge2s-1$, gives independent
uniform values and gradients, since this is a surjective linear map
of coefficient spaces.
\end{proof}

\begin{lemma}\label{nonsingular}
Let $f_1,\ldots,f_r$ be polynomials of degree at most $D$ in $r$
variables over a field $k$. At most $(D+1)^r$ of their common zeros
in $k^r$ have invertible Jacobian.
\end{lemma}
\begin{proof} Add \(\tau X_i^{D+1}\)
to \(f_i\) with \(\tau\) an indeterminate. Each such zero lifts to
a solution of the perturbed system in \(k[[\tau]]^r\). Having solved
through degree \(j-1\), choose the vector coefficient of \(\tau^j\)
by solving the linear system with the original Jacobian, for
\(j\ge1\). The perturbation has a factor \(\tau\), so it adds only
known terms at that step. Different constant terms give different
solutions over \(k((\tau))\). The quotient by the perturbed equations
over this field has dimension at most \((D+1)^r\), since replacing
\(X_i^{D+1}\) by \(-f_i/\tau\) lowers total degree. Only the
monomials with all exponents at most \(D\) are needed, and we never
divide by $D+1$. In the later application $D+1=7540$, so this
avoids excluding odd characteristics dividing that integer. Evaluation onto any
finite set of different solutions is surjective by ordinary polynomial
interpolation. This proves the bound.
\end{proof}

\section{Thinning the odd quadrangle}\label{thinning}
Take \(k=\mathbb F_q\) of odd order and \(E=\mathbb F_{q^7}\).
Thus \(Q=q^7\). We work in a fixed affine chart of \(W(Q)\).

In fixed symplectic coordinates keep points with first coordinate
one after normalization and lines which are graphs of symmetric
two-by-two matrices over the first two coordinates. Such a line
is totally isotropic since the form on \((a,b),(a',b')\) is
\(a\cdot b'-a'\cdot b\). There are \(Q^3\) points, \(Q^3\)
lines and \(Q^4\) edges, since each retained line has \(Q\)
retained points. Each chart point lies on \(Q\) chart lines. Specifying
the image of a vector with first coordinate one imposes two independent
linear conditions on a symmetric two-by-two matrix.

Encode an edge by the four normalized coordinates of its point
and the six Plücker coordinates of its line normalized by the first
minor. The latter are the coordinates of the exterior product of a
basis, divided by that minor, which is nonzero in this chart.
This encodes incidences injectively. In a fixed \(k\)-basis of
\(E\), each edge is a vector in \(k^{70}\). Choose a uniform
polynomial \(F\) on this space of total degree at most \(359\).
Keep the edges where \(F\) vanishes. Their expected number is
\(Q^4/q=q^{27}\).

\textbf{A fixed core.} Take the core in its line orientation. Consider
only cores of the full chart extending to a petal there, before the
random choice. The number of such labelled cores is at most \(Q^8\).
Indeed \(u\) has \(Q^3\) choices, \(y,z\) meeting it each at most
\(Q^2\) choices as every chart point has degree \(Q\), and \(\lambda\)
at most \(Q\). The two other points are determined.

For this core, \eqref{e3} parametrizes all possible petals. Regard \(t\)
as a vector \(T\in k^7\). The seven edge maps \(E_j(T)\) correspond
to
\begin{equation}
 (y,[a]),\ (v,[a]),\ (z,[b]),\ (v,[b]),\
 (v,c),\ (x,c),\ (x,\lambda).                              \label{e4}
\end{equation}
Only parameters giving actual embeddings in the chart are considered.
At a fixed core in odd characteristic, distinct parameters give petals
disjoint outside the core. The points $[a],[b],c$ each determine $t$,
and they lie respectively on $y$, on $z$, and off both lines.
The line $v$ meets $y,z$, while $x$ is disjoint from them, and both
lines determine $t$. These facts rule out all unintended equalities
between the five new objects of different petals.
We record two properties at all such parameters.

\begin{enumerate}
\item Each \(E_j\) can be written with a common denominator for its
   coordinates, of numerator and denominator degrees at most 21 over
   \(k\), with denominator nonzero there. Before normalization, the
   point vectors have degree at most one in \(t\), and line vectors
   degree at most two by taking exterior products. The basis used
   for \eqref{e3} differs from the chart basis by a fixed linear map. If
   numerator and denominator over \(E\) have degree at most \(\rho\),
   expansion over \(k\) gives coordinate polynomials of degree at
   most \(\rho\) before division. To divide, solve the seven-by-seven
   linear system of multiplication by the denominator in \(E\).
   Cramer's rule gives degree at most \(7\rho\) for both numerator and
   denominator, with the same determinant for all coordinates of
   that point or line. To combine the point and line coordinates,
   multiply point numerators by the line denominator and line
   numerators by the point denominator. The degree bound is $7+14=21$. These are rational identities, so the calculation
   respects formal differentiation even in small characteristic.
\item Each differential \(dE_j\) is injective on \(k^7\). For the first
   six maps, the point is represented by a vector \(h_0+t h_1\) with
   \(h_0,h_1\) independent over \(E\). For the last map use instead
   the line coordinate \(l\wedge(a+\kappa b)\). Independence follows
   from \eqref{e3} in odd characteristic, since the coefficient of \(t\)
   is \(-2\kappa e_2\wedge f_1\) and the constant term is independent
   of it. Normalization of such a vector by
   any nonzero coordinate gives a map with nonzero derivative over
   \(E\), since \(h_1\) is not a multiple of \(h_0+t h_1\).
   The differential in \(k\)-coordinates acts on increments in \(E\)
   by multiplication by this vector derivative and thus has rank
   seven over \(k\). Equivalently one may substitute \(t+\epsilon h\)
   with \(\epsilon^2=0\) into the same division formula.

\end{enumerate}
Call a surviving petal singular if the seven functions \(F(E_j(T))\)
have singular Jacobian at its parameter. Multiply each function by
the \(359\)th power of its common denominator. This gives seven
polynomials of degree at most \(21\cdot359=7539\) over \(k\).
At a valid surviving parameter the multiplication just rescales
each Jacobian row by a nonzero scalar. The additional derivative
term vanishes because $F(E_j(T))=0$. This remains true if the
characteristic divides $359$. By Lemma~\ref{nonsingular} there are at
most \(7540^7\) nonsingular surviving petals at this core. Indeed
a parameter specifies the two lines and all three points of the
petal uniquely.

\textbf{Controlling singular petals.} Suppose a core survives with \(25\)
singular surviving petals, pairwise disjoint outside the core. Call
the core bad. Select candidate
collections in the original chart, requiring distinct embeddings with
all the prescribed disjointness. For each such collection, all \(5+25\cdot7=180\)
edges are distinct. The probability all survive is \(q^{-180}\).
Conditional on survival of all these edges, their gradients are still uniform and
independent, by Lemma~\ref{interpolation} since \(2\cdot180-1=359\).
For each petal the chain rule composes seven independent uniform
linear functionals on \(k^{70}\) with the seven injective differentials
in \eqref{e4}. Each resulting row is uniform on the dual of \(k^7\), since
every linear functional on a subspace extends to the full space.
These rows are all independent, also across petals. A random
seven-by-seven matrix is singular with probability at most
\(\sum_{i=0}^6 q^{i-7}\le 2/q\), by exposing its rows in order.

There are at most \(Q^{25}\) ordered choices of parameters per
core. By a union bound the expected number of bad cores is at most
\begin{equation}
         Q^{8+25}q^{-180}(2/q)^{25}=2^{25}q^{26}.            \label{e5}
\end{equation}

Delete one of the five core edges per bad core. Some outcome has
at least \(q^{27}-2^{25}q^{26}\) edges left, at least \(q^{27}/2\)
for \(q\ge2^{26}\). A copy of \(H_m\)
with line bases would still need \(m\) petals disjoint outside the
core. At most \(7540^7\) can be nonsingular, and any choice of 25
of the others would have caused that core to lose an edge. Thus
\(m\ge m_0\) is impossible. Point bases, \(K\) and \(C_6\) were
already excluded before thinning. Since we use \(2q^{21}\) vertices,
this proves the lower exponent \(27/21=9/7\). Taking \(q\) through
powers of three and padding by isolates proves the assertion for
every sufficiently large \(n\).

\section{Comparison, verification and remaining questions}\label{scope}

The random algebraic method of Bukh~\cite{B} and Bukh and
Conlon~\cite{BC} underlies the thinning construction. Their
finite-field point-count dichotomy~\cite[Lemma~2.7]{BC} can also
be applied to the same affine chart to give the exponent $9/7$
with a threshold depending on that dichotomy. The value-and-gradient
argument here supplies an elementary proof with the explicit
threshold $7540^7+25$, uniformly in odd characteristic.
For comparison, fix a core and let $X$ count its surviving petals
in a value-only thinning using a random polynomial of total degree
at most $359$, as above. Independence of edge values gives
\[
\mathbb E\bigl[\boldsymbol 1_{\text{core survives}}(X)_{25}\bigr]
\le Q^{25}q^{-180}=q^{-5}.
\]
Here $(X)_{25}$ is the falling factorial. A bounded-or-large dichotomy for the constructible
parameter set, with large meaning at least $q/2$, bounds the expected
number of large surviving cores by
$Q^8 q^{-5}/(q/4)^{25}=4^{25}q^{26}$ for sufficiently large $q$.
This gives the same exponent with an unspecified fixed bound for the
small fibres. The explicit derivative argument avoids this
point-count input.
No optimality is claimed for this threshold. Derivative conditions
over finite fields also occur in the smoothness arguments of
Poonen~\cite{Poonen} and Bucur and Kedlaya~\cite{BK}.
The present tests restrict one polynomial to seven moving incidences
of a prescribed quadrangle.
For another coefficient-space approach, Yang~\cite[Proposition~4.2
and Corollary~4.3]{Yang} proves generic fibre finiteness for balanced
rooted graphs in a symmetric random algebraic model. That argument
provides a fixed forbidden power without an explicit bound on its
size. Here the coordinate model is a fixed incidence geometry and
the seven injective edge differentials give a direct uniform bound.

The proof is independent of finite enumeration. The accompanying
programs check small instances of the templates and local derivatives.
The prime charts of orders two and three contain no complete
line-oriented petals. The rank-seven conclusion over an extension
field follows from Section~\ref{thinning}.

The individual upper exponent for $H_m$, the sharp exponent of
$\operatorname{ex}(n,\{J,K\})$, and whether $C_6$ is needed in
$\mathcal F_m$ remain undetermined here. Dropping $K$ or $H_m$
from $\mathcal F_m$ leaves an extremal number of order $n^{4/3}$,
as the geometric witnesses show. The effect of dropping $C_6$
is not settled by the present argument.

\paragraph{AI assistance.}
AI systems assisted with mathematical exploration, proof checking,
literature searches, computation and exposition. The author is
responsible for the statements, proofs and references.

\end{document}